\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\SM}{\mathsf{StoqMA}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\BQP}{\mathsf{BQP}}

\title[Transverse fields and Hamiltonian complexity]{A transverse field makes the StoqMA phase\\ of symmetric two-qubit interactions QMA-complete}
\author{Chris Ozols}
\date{December 26, 2026}

\hypersetup{pdftitle={A transverse field makes the StoqMA phase of symmetric two-qubit interactions QMA-complete},pdfauthor={Chris Ozols}}

\begin{document}

\begin{abstract}
K.~Marwaha and J.~Sud asked whether transverse fields affect the complexity phases of positive sums of a symmetric two-qubit interaction. Take $aXX+bYY+cZZ$ with $a>b>c$ and distinct Bell levels. Assume efficiently approximable interaction and field coefficients. When the singlet is first excited, a fixed field $yY+zZ$ with nonnegative strengths gives $\QMA$-completeness if $y\ne0$ and $\SM$-completeness otherwise. When the singlet is lowest the problem remains $\QMA$-complete, and when it is second or third excited we give a classical randomized polynomial-time algorithm. The same conclusions hold with unit strength at every site. The classifications have been proved in Lean~4 without assumed theorems. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In Section~6 (Discussion), under \emph{Transverse fields}, K.~Marwaha and J.~Sud \cite[p.~18]{MS} ask
\begin{quote}
An interesting open question is whether transverse fields would affect the complexity phases shown in Fig.~2.
\end{quote}
With nonnegative strengths the answer is yes for the Ising field $Y$ of their Section~4. The other transverse axis $Z$ preserves all three classifications.

A qubit has space $\mathbb C^2$ with orthonormal basis $\ket0,\ket1$. Write $X\ket j=\ket{1-j}$, $Z\ket j=(-1)^j\ket j$ and $Y=iXZ$. Juxtaposition on different sites denotes tensor product. Use one fixed interaction
\[
 K=aXX+bYY+cZZ,\qquad a>b>c,\qquad (a+b)(a+c)(b+c)\ne0.
\]
The axes refer to these ordered coefficients. We write $\ket{ij}=\ket i\otimes\ket j$. The Bell basis consists of
$\psi^\pm=(\ket{01}\pm\ket{10})/\sqrt2$ and
$\phi^\pm=(\ket{00}\pm\ket{11})/\sqrt2$.
On $\psi^-,\psi^+,\phi^+,\phi^-$ the signs of $(XX,YY,ZZ)$ are respectively $(-,-,-),(+,+,-),(+,-,+),(-,+,+)$ since $YY=-XX\,ZZ$. Thus the triplet levels relative to the singlet $\psi^-$ are
\[
 \alpha=2(a+b),\qquad \beta=2(a+c),\qquad \gamma=2(b+c).
\]
Adding $(a+b+c)I$ to $K$ gives the convention of \cite[(1)]{MS}. For that convention add $(a+b+c)\sum_{i<j}w_{ij}$ to both thresholds as well, allowing for rounding as in Section~\ref{sec:finish}. We treat the three regions of their Figure~2, excluding all level ties.

\subsection*{Problem}
On $(\mathbb C^2)^{\otimes n}$ take
\begin{equation}\label{eq:model}
 H=\sum_{i<j} w_{ij}K_{ij}+\sum_i h_i F_i,\qquad F=xX+yY+zZ,\qquad x^2+y^2+z^2=1 .
\end{equation}
Indices give the sites acted on, with identity elsewhere. We allow any graph on $0,\ldots,n-1$, with $w_{ij}\ge0$ and zero denoting absence. As in \cite[Definition~1]{MS}, $+$ as a superscript denotes sums with nonnegative weights. We fix the direction in the frame of $K$ and take transverse to mean $x=0$, equivalently $XF+FX=0$. Marwaha and Sud use $\{XX,Y\}^+$ and do not prescribe an axis for general $K$. In II below, $X$ has the largest absolute coupling.

Fix an integer $k\ge0$ and put $B=(n+2)^{k+1}$. Give $n$ in unary, weights and strengths of absolute value at most $B$, and thresholds $L,U$ with $U-L\ge1/B$. Use binary rationals in an explicit array as in Section~\ref{sec:provenance}. All fixed reals are \emph{specified}. For each, a deterministic algorithm on unary $j$ must approximate it by a rational within $1/(j+1)$ in time polynomial in $j+1$. Algorithms may depend on the constants and the case. Distinguish $\lambda_{\min}(H)\le L$ (yes) from $\lambda_{\min}(H)\ge U$ (no), promised one of the two. No spectral gap is promised.

We count bit operations and require polynomial time on all inputs and coin strings. Completeness means membership and hardness under deterministic polynomial-time many-one reductions preserving both answers. In $\BPP$ a classical algorithm with fair bits is correct with probability at least $2/3$. In $\QMA$ a polynomial-time classical algorithm produces a quantum circuit. Some witness must be accepted with probability at least $2/3$ on yes inputs and every witness with probability at most $1/3$ on no inputs. In $\BQP$ there is no witness. Use NOT, controlled NOT, Toffoli (flip when both controls are one), Hadamard $(X+Z)/\sqrt2$ and $\operatorname{diag}(1,e^{i\pi/4})$, accepting on output one. In $\SM$ use just the first three gates and accept on projection onto $\ket+=(\ket0+\ket1)/\sqrt2$. Use polynomial-time computable rational thresholds in $[1/2,1]$ depending on input length with inverse polynomial separation. A witness is any unit vector on the witness qubits. Other qubits start in $\ket0,\ket1$ or $\ket+$.

\begin{theorem}\label{thm:main}
For every $k$ the table holds with no field and under each of three rules for a fixed direction. The $h_i$ may be independently nonnegative, all equal to a common nonnegative input, or all equal to one. Here $\mathrm Q,\mathrm S$ mean $\QMA$-complete and $\SM$-complete, and $\mathrm B$ means in $\BPP$.
\[
\begin{array}{c|ccc}
 &\mathrm{I}\ (\gamma>0)&\mathrm{II}\ (\gamma<0<\beta)&\mathrm{III}\ (\beta<0)\\ \hline
 \text{no field}&\mathrm Q&\mathrm S&\mathrm B\\
 y=0 &\mathrm Q&\mathrm S&\mathrm B\\
 x=0,\ y\ne0 &\mathrm Q&\mathrm Q&\mathrm B\\
 xy\ne0 &\mathrm Q&\mathrm Q&\text{in }\BQP
\end{array}
\]
In the last entry even one edge of weight one with strengths $r>0,s\ge0$ has no basis obtained from the computational basis by a tensor product of two single-qubit unitaries in which the off-diagonal entries are real and nonpositive.
\end{theorem}

Thus for $2XX+\tfrac12 YY-ZZ$ the positive $Y$ and $Z$ fields give $\mathrm Q$ and $\mathrm S$, respectively. We claim no strict class separation. In III the largest absolute coupling is on $Z$. If transverse means perpendicular to that axis, our classical bound covers $X,Y$. Classical polynomial time remains open here for $xy\ne0$.

\begin{theorem}\label{thm:signs}
Allow independently signed $h_i$ along $X$ or in a fixed direction in the $YZ$ plane. For $X$ the row remains $\mathrm Q,\mathrm S,\mathrm B$. In the plane the first two entries are both $\mathrm Q$. In III the answer is $\mathrm B$ if $z=0$, $\mathrm S$ if $y=0$ and $\alpha<0$, and $\mathrm Q$ otherwise.

With independent rational $Y,Z$ strengths per site bounded in absolute value by $B$, the row is $\mathrm Q,\mathrm Q,\mathrm B$ if both are nonnegative or if $Y$ strengths are free and $Z$ strengths have a common sign. With both signs free for both coefficients all three entries are $\mathrm Q$.
\end{theorem}

\subsection*{Earlier results and method}
We use the Pauli form of Cubitt and Montanaro \cite[Lemmas~8 and~9]{CM} and Marwaha and Sud \cite[(1), (3)]{MS}, with no one-site part in $K$. For signed \emph{edge} weights Cubitt and Montanaro \cite[Theorem~7 and Lemma~23]{CM} give $\QMA$-completeness throughout since at least two couplings are nonzero. With arbitrary one-site terms their Theorem~5 gives this even for equal edge weights on a square lattice.

Without fields Marwaha and Sud \cite[Theorems~2--5]{MS} give I and II, with I due to Piddock and Montanaro~\cite{PM}. They reduce III to augmented EPR with term $(tI+XX+tYY-ZZ)/2$, $-1\le t\le1$. Their $\BPP$ conclusion assumes their Conjecture~2. The reduction simulates edges. With one-site terms we would still need an algorithm for the resulting fields.

Chen and Liu \cite[Corollaries~C.16 and~C.17]{CL} give fully polynomial randomized approximation schemes for six-vertex partition functions and ordinary EPR. The former count Eulerian orientations of loopless four-regular multigraphs with incoming pairs weighted equally on complements and the three weights satisfying the triangle inequalities. For $Q=\sum w_{ij}(\phi^+(\phi^+)^*)_{ij}$ on any graph they approximate $\lambda_{\max}(Q)$ and also $\tr e^{tQ}$ for rational $t>0$ with $t\sum w_{ij}$ polynomially bounded. The weights in both results are nonnegative rationals. We use their symmetric product inside a trace and the idea of penalizing violations of constraints \cite[Section~2.3]{CL}. Zhang and Cui~\cite{ZC} use this trace reduction for augmented EPR on bipartite graphs, even with different rational parameters. They explain the obstruction to conserving the number of ones around odd cycles.

The companion paper \cite[Theorems~1 and~2]{Oz} gives $\BPP$ for augmented EPR on any graph with a shared rational parameter, or a fixed one admitting randomized polynomial-time approximation in reciprocal accuracy. We adapt its trace comparison and sampling and extend its heat bath \cite[Lemma~6, Proposition~7 and Lemma~8]{Oz} from the six pairs of ports to all eight even subsets and from equal to unequal wire penalties. The splitting argument now uses a vector of mixed degrees in exterior algebra.

Bravyi, Gosset, Liu and Wong \cite[Corollary~1]{BGLW} already give the quantum upper bound throughout III for the nonnegative rules, including $xy\ne0$. Rayudu and Takahashi \cite[Theorem~11]{RT} give a gap of at least $h/4$ upon adding a uniform longitudinal field $-hZ$, $h>0$, to their field-free Lee--Yang interactions. For Suzuki--Fisher Hamiltonians with rational coefficients, Wei \cite[Corollaries~6.2 and~6.3]{Wei} gives a deterministic classical algorithm with fixed bounds on degree and coefficient size and a fixed positive lower bound on the longitudinal fields. With vanishing fields allowed, his guarantee under the first two bounds is additive $\eps n$ for fixed $\eps>0$. Our classical bound for $xy=0$ allows arbitrary degree, polynomial weights, zero fields and inverse polynomial absolute error together.

In II we follow Marwaha and Sud \cite[Lemmas~4, 5, 7, 8 and~10]{MS} in using Bell pairs to amplify one coupling, different sites to cancel another, an odd chain and a two-site encoding. We choose a triangle with known ground vectors and bound field projections along the whole chain. On aligned pairs the flip amplitude is squared. Its phase lets us produce both signs of a field and then reverse a coupling to obtain $XX+ZZ$.

\subsection*{Conventions}
Use inner products conjugate linear in the first entry, adjoint $A^*$ or $A^\dagger$, transpose $A^t$, trace $\tr$, operator norm and $[A,B]=AB-BA$. A unit maximizer $v$ of a Hermitian form is an eigenvector by differentiation along $u,iu$ for $u\perp v$. Induction on $v^\perp$ gives an orthonormal eigenbasis. Commuting Hermitian matrices preserve each other's eigenspaces, so diagonalize together. Apply functions to eigenvalues in such a basis. Extreme eigenvalues are extrema on the unit sphere, so move by at most the norm of a perturbation. The ground space is the least eigenspace, the gap the distance to the next distinct eigenvalue.

\section{A heat bath for even subsets}\label{sec:bath}

Take $G\ge1$ gates, each with two or four ports. Pair all ports into $M$ wires. At gate $v$ give each even subset $S$ of its ports a nonnegative weight $f_v(S)$ with $f_v(\varnothing)>0$. A configuration $x$ chooses a subset of positive weight at each gate. Use the membership bits at the ports. A wire $e$ has weight $1$ on equal bits and $q_e$ on unequal bits, where $0<q\le q_e\le1$. Multiply the gate and wire weights. Write $Z(\mathbf q)$ for their sum over configurations and $\pi$ for the normalized law. For each four-port gate require that none of the four numbers
\begin{equation}\label{eq:polygon}
 \sqrt{f_v(S)f_v(S^c)},\qquad S=\varnothing,12,13,14,
\end{equation}
exceed the sum of the other three. Here $ij$ denotes the pair of ports $i,j$ in a local numbering.

\begin{lemma}\label{lem:gap}
Choose a uniform gate and draw its state from $\pi$ conditionally on all the other gates. Put $Pg(x)$ equal to the expected next value of $g$ from $x$. In the inner product $\ip fg_\pi=\E_\pi(\bar f g)$, $P$ is self-adjoint, fixes constants and has spectrum in $[0,1-q^6/(16G)]$ on their orthogonal complement.
\end{lemma}
\begin{proof}
Use the ports as $d=2M$ modes, ordered with the two of each wire consecutive. In the complex exterior algebra on these modes let the ordered wedges $\ket S$ form an orthonormal basis, with empty wedge $\ket\varnothing$. Write $c_i^\dagger$ for left wedge multiplication by the $i$th basis vector and $c_i$ for its adjoint. They add and remove $i$, respectively, with sign $(-1)^{|\{j\in S:j<i\}|}$, giving zero when impossible. Thus for $\{A,B\}=AB+BA$,
\[
 \{c_i,c_j^\dagger\}=\delta_{ij} I,\qquad
 \{c_i,c_j\}=\{c_i^\dagger,c_j^\dagger\}=0.
\]
At distinct modes exchanging the order reverses just the later mode's sign. At one mode addition and removal in opposite orders give complementary projections. In the span $\mathcal L$ of the $2d$ operators use the Euclidean norm of coefficients. For $D,E$ with rows $u,v$ we have $\{D,E^\dagger\}=uv^*I$. Taking the trace at $D=E$ gives $\|u\|^2=2^{1-d}\tr(D^\dagger D)$, also proving independence.

At each gate choose amplitudes $p_S$ of moduli $\sqrt{f_v(S)}$, requiring at four ports
\[
 p_\varnothing p_{1234}=p_{12}p_{34}-p_{13}p_{24}+p_{14}p_{23}.
\]
Indeed, pair the lengths in~\eqref{eq:polygon} in two groups. In each group the length of a vector sum runs from the absolute difference to the sum. The two intervals intersect by hypothesis, so the four vectors can sum to zero. Absorb signs in the phases, which can be chosen independently for the disjoint products. Set $T_{ij}=p_{ij}/p_\varnothing$ for $i<j$ in the local order, extend by skew symmetry, and set entries between gates to zero. Put
\[
 A=\tfrac12\sum_{ij} T_{ij} c_i^\dagger c_j^\dagger,\qquad
 u=\left(\prod_v p_{v,\varnothing}\right)e^A\ket\varnothing .
\]
The exponential is a finite sum and factors by gate since two creations commute past two others. On four ports the quadratic term contributes the three pairings with signs $+,-,+$ from sorting the wedge. Higher terms there vanish. Thus the coordinates of $u$ have squared moduli $\prod_v f_v(x_v)$ on configurations and vanish elsewhere, since changing to wire order affects only signs.

Now $[c_i,A]=\sum_j T_{ij}c_j^\dagger$ commutes with $A$, so
$e^A c_i e^{-A}=c_i-\sum_j T_{ij}c_j^\dagger$. These operators anticommute and have common kernel $\mathbb C u$, since the $c_i$ have common kernel spanned by the empty wedge. Orthonormalize their coefficient rows within each gate, obtaining $d_i$. The gates use disjoint modes. Thus $\{d_i,d_j^\dagger\}=\delta_{ij} I$, $\{d_i,d_j\}=0$, the kernel is unchanged and $d_i^\dagger d_i\le I$ gives $\|d_i\|\le1$.

Let $Q$ be diagonal on all occupations, with entries the products of wire weights, and write $\|\phi\|_Q^2=\ip{\phi}{Q\phi}$. We claim
\begin{equation}\label{eq:weighted}
 \ip{u}{Q\phi}=0\quad\Longrightarrow\quad
 \tfrac14 q^2\|\phi\|_Q^2\le\sum_i\|d_i\phi\|_Q^2 .
\end{equation}
As in the splitting argument of \cite[Section~3]{Oz}, express $Q$ as an average of products $W$ preserving this orthogonality. In a current product $Q_e\otimes V$, replace an untreated wire factor by
\[
 Q_e\pm\sqrt{1-q_e^2}\,D,
\]
with equal probabilities. Take $D$ traceless Hermitian on the even block, zero on the odd block. The equation $\ip{u}{(D\otimes V)\phi}=0$ imposes at most two real linear conditions in dimension three. Normalize a nonzero solution to have eigenvalues $1,-1$ on the even block. Both replacements preserve orthogonality. Choose separately in each branch until all factors are treated.

For each final product put $R=W^{1/2}=\bigotimes_e R_e$. The modified even block has eigenvalues $1\pm\sqrt{1-q_e^2}$ and determinant $q_e^2$, and the odd block is $q_e I$. Hence $\log(R_e/\sqrt{q_e})$ is traceless on even and zero on odd. For consecutive modes $j,k$ it lies in the span of
\[
 c_j^\dagger c_j+c_k^\dagger c_k-I,\qquad c_j^\dagger c_k^\dagger,\qquad c_k c_j .
\]
The first reads the number of occupied bits minus one and the others interchange $00$ and $11$ in the two directions, the preceding signs occurring twice. By $[AB,C]=A\{B,C\}-\{A,C\}B$ the commutator with the logarithm preserves the four-dimensional span for this pair and vanishes on the other modes. This holds for conjugation by $R_e$ with identity action on other modes, by exponentiating the commutator (differentiate $e^{tH}Ce^{-tH}$ repeatedly at zero).

The eigenvalues of $R_e$ lie in $[q_e/\sqrt2,\sqrt2]$ since $1-\sqrt{1-q_e^2}\ge q_e^2/2$. In an eigenbasis inverse conjugation multiplies entries by ratios at most $2/q$. By the trace formula this bounds its coefficient norm on the pair. The pair spaces are orthogonal summands of $\mathcal L$, so the same bound holds for inverse conjugation by $R$.

Form the column $D'$ with entries $D_i'=Rd_iR^{-1}$. If $C$ has their coefficient rows then $J=CC^*\ge(q^2/4)I$, by applying the inverse bound to each linear combination. We have $\{D_i',D_j'{}^\dagger\}=J_{ij}I$ and $\{D_i',D_j'\}=0$. Hence $b=J^{-1/2}D'$ satisfies the original anticommutation relations. The $b_i^\dagger b_i$ are commuting projections, since $b_i^2=0$, $b_i b_i^\dagger=I-b_i^\dagger b_i$ and two interchanges give a plus sign. Their common kernel is $\mathbb C Ru$ by invertibility. On its orthogonal complement their sum is at least identity by simultaneous diagonalization. Since $R\phi\perp Ru$,
\[
 \sum_i\|R d_i\phi\|^2\ge(q^2/4)\sum_i\|b_iR\phi\|^2
 \ge(q^2/4)\|R\phi\|^2,
\]
where the first inequality uses $D'=J^{1/2}b$ coordinate by coordinate. The two outer expressions are linear in $W$, giving~\eqref{eq:weighted} on averaging.

For a mean-zero function $g$ put $\phi_x=g(x)u_x$, zero off the support. Then $\ip{u}{Q\phi}=0$ and $\|\phi\|_Q^2=Z(\mathbf q)\E_\pi|g|^2$. For $d_i$ at $v$ restrict to a slice $y$ fixing the outside bits. This projection commutes with $d_i$, so $d_i u_y=0$. Write $m_y$ for the conditional mean, zero on empty slices. Throughout the slice, including unsupported states, the wire product lies between $q^4$ times the product on wires missing $v$ and that product itself. Thus
\[
 \|d_i\phi_y\|_Q^2\le q^{-4}\|\phi_y-m_yu_y\|_Q^2 .
\]
Sum over the orthogonal slices and at most four operators per gate. By~\eqref{eq:weighted},
\[
 \E_\pi |g|^2\le16q^{-6}\sum_v\E_\pi |g-\E_\pi(g\mid x_{-v})|^2.
\]
Each conditional expectation is the orthogonal projection onto functions of the other gates, as the residual sums to zero conditionally. The transition operator $P$ is their average, so $0\le P\le I$ and it fixes constants. The last sum is $G\ip{g}{(I-P)g}_\pi$, proving the bound.
\end{proof}

\begin{lemma}\label{lem:sample}
Suppose all weights are rational, the gate entries are at most $2$, and $1/M\le q_e\le1$. In randomized time polynomial in the network bit length we can estimate $Z(\mathbf q)$ within a factor two with probability at least $31/32$.
\end{lemma}
\begin{proof}
Interpolate linearly from all ones to $\mathbf q$ in $J=2M^2$ equal steps. The initial sum is the product of local sums. Each successive ratio is the expectation under the preceding law of the product of new over old weights on wires with unequal ends. Each factor is at least $1-1/(2M)$, so the observation lies in $[1/2,1]$ by $(1-t)^M\ge1-Mt$ for $0\le t\le1$. Multiply the initial sum by the sample means, using $S=512J$ fresh samples per step.

Under independent exact sampling each mean divided by its expectation has mean one and variance at most $1/S$, since the observation has variance at most $1/4$ by measuring deviations from $1/2$. Their product has mean one and variance at most
$(1+1/S)^J-1\le e^{1/512}-1\le 2/512$
by the geometric series. The probability of deviation at least $1/2$ is at most $1/64$ by bounding the squared deviation below on that event.

Let $D$ be the largest denominator bit length of a positive gate entry. Every stationary mass is at least $2^{-H}$, where
\[
 H=G(D+4)+M\lceil\log_2 M\rceil,
\]
since each gate has at most eight states of weights in $[2^{-D},2]$. For each sample start at all empty subsets and take
\[
 T=16GM^6(H+\lceil\log_2(128JS)\rceil+1)
\]
updates. The density relative to stationarity evolves by $P$ by self-adjointness. At a point mass its difference from one has squared norm $1/\pi(x)-1$. By Lemma~\ref{lem:gap} the final total variation distance (half the sum of absolute probability differences) is at most
$2^{H/2}e^{-T/(16GM^6)}/2\le1/(128JS)$,
since half the mean absolute difference is bounded by half its root mean square.

List the at most $8G$ choices of gate and state. Normalize the gate weights times incident wire factors at each gate and divide by $G$. Round cumulative probabilities down to multiples of $2^{-l}$, where $l=\lceil\log_2(128JST\cdot8G)\rceil$. The last endpoint stays one. Sample by locating a uniform $l$-bit fraction in the half-open intervals. Each length changes by at most $2\cdot2^{-l}$, costing at most $8G2^{-l}$ in total variation. Stochastic matrices contract the sum of absolute differences by the triangle inequality, and adjoining an independent law preserves it. Replacing transitions and samples successively costs, including mixing, at most $2JS/(128JS)=1/64$ in total variation, which bounds the increase of any failure probability.

The counts are polynomial. For each update recompute from the bits of the configuration. Each sum can use the product denominator, and the bit length of a product is at most the sum of the bit lengths. The interpolation, transition probabilities, observations, means and final product have a fixed number of such stages, each with polynomially many entries. Ordinary integer arithmetic and comparisons with powers of two therefore suffice in polynomial time on all coin strings.
\end{proof}

\section{The classical algorithm}\label{sec:algorithm}

\begin{proposition}\label{prop:classical}
There is a randomized ground-energy decision algorithm with success probability at least $31/32$ for
\begin{equation}\label{eq:cone}
 H=\sum_e(-C_eXX+B_eYY+A_eZZ)_e+\sum_i(g_iZ_i-h_iX_i),
 \qquad C_e\ge\max(|A_e|,|B_e|),\quad h_i\ge0 .
\end{equation}
For rational data it takes time polynomial in the explicit input length, the sum of absolute coefficients and $1/\Delta$, where $\Delta=\min(1,U-L)$. It tolerates a perturbation of norm at most $\Delta/16$ between this matrix and the one in the promise.
\end{proposition}
\begin{proof}
With no sites compare zero to the threshold midpoint. Otherwise let $W$ be one plus the sum of absolute coefficients. Put
\[
 \tau=\lceil64(n+6)/\Delta\rceil,\qquad
 r=\lceil512\tau W^2/\Delta\rceil,\qquad \delta=\tau/r,\qquad t=\delta/2 .
\]
Use $I-tJ$ for each edge term and each separate single-site term $J$. Include identities on every site and put a further identity on either side of each $I+t h_i X_i$ on that site. One period $P$ consists of this list and its reverse. Each factor is positive definite since $tW<1$, so $P$ is invertible and positive definite as a matrix times its adjoint. The sum of norms of the changes from identity in a period is at most $s=\delta W\le1/512$. The terms of degree $j$ in the expansion have total norm at most $s^j/j!$ by counting all orders of distinct positions. Thus
\[
 \|P-I+\delta H\|\le\sum_{j\ge2}s^j/j!\le s^2.
\]
For $\lambda=\|P\|$ and the promised minimum $E$, the variational principle gives
\begin{equation}\label{eq:period}
 1/2\le\lambda\le2,\qquad
 |\lambda-(1-\delta E)|\le s^2+\delta\Delta/16\le\delta\Delta/8 .
\end{equation}

Expand $\tr(P^r)$ by inserting bit strings between consecutive factors and identifying the last string with the first. Take every occurrence other than $I+th_i X_i$ as a gate, with input and output ports for the sites it acts on. The diagonal one-site gates have two positive entries. On an edge the four complementary pairs of even states have weights
\[
 1-tA_e,\quad 1+tA_e,\quad t(C_e+B_e),\quad t(C_e-B_e)
\]
for unchanged equal bits, unchanged unequal bits, flipped equal bits and flipped unequal bits, respectively, since $YY$ flips with sign minus on equal and plus on unequal bits. They satisfy~\eqref{eq:polygon}. The first two differ by at most the sum of the last two, and each of the last two is at most the sum of the first two. Every gate entry is at most two and the empty entry is positive.

Join each output to the next input on its site, cyclically. Between them the bit propagates unchanged except for at most one $I+th_iX_i$. Consequently the wire has equal-bit weight one and mismatch weight $u_e=0$ or $th_i$, respectively. The identities ensure that every site occurs and that these rules determine the intervening bits uniquely. This gives $Z(\mathbf u)=\tr(P^r)$. Raise each $u_e$ to $q_e=\max(u_e,1/M)$. We have
\begin{equation}\label{eq:trace}
 \lambda^r\le\tr(P^r)\le Z(\mathbf q)\le 2^n e^4\lambda^r .
\end{equation}
The first two inequalities use positivity of the spectrum and nonnegative entries. Expand in the increases $q_e-u_e$. Selecting an increase inserts $X$ after the source gate on an unchanged wire, or replaces the existing flip factor by $X$, times the increase. This applies also across the trace seam. For $j$ selections at most $j$ periods change. Each changed period has norm at most $e^s\le2$ before the scalar increases, by multiplying the factor bounds and using $\|X\|=1$. Every unchanged one has norm $\lambda\ge1/2$. Bound the trace in absolute value by dimension times norm and sum over subsets, obtaining $2^n\lambda^r(1+4/M)^M$.

Use Lemma~\ref{lem:sample} and return low if the estimate is at least $a_0^r$, where $a_0=\max(0,1-\delta(L+U)/2)$. Put $x=3\delta\Delta/16<1$. If $E\le L$, \eqref{eq:period} gives $a_0\le\lambda(1-x)$ since $3\delta\Delta/8\ge\lambda x$. Thus $a_0^r\le\lambda^r e^{-rx}<\lambda^r/2$, as $rx\ge12(n+6)$. If $E\ge U$, we get $a_0\ge\lambda(1+x)$, so $a_0^r\ge\lambda^r e^{rx/2}>2^{n+1}e^4\lambda^r$, using $e^{x/2}\le(1-x/2)^{-1}\le1+x$. This proves correctness by~\eqref{eq:trace}. All lists and exponents have polynomial size in the stated parameters. The same bit estimates as in Lemma~\ref{lem:sample} apply to the rational comparison.
\end{proof}

To permute Pauli axes with signs, choose the new diagonal involution, its unit eigenvector of eigenvalue one and the image of that vector under the new flip. Anticommutation makes the latter vector a unit eigenvector of eigenvalue minus one. In this basis the two involutions are $Z,X$ and the third axis is fixed by $Y=iXZ$.

In region III take old $Z$ to the real flip $X$ with sign making its field nonpositive, and whichever of old $X,Y$ has a field to the diagonal $Z$ (either if both absent). Choose the remaining sign for a right-handed frame. Since $-c>\max(|a|,|b|)$ this gives~\eqref{eq:cone} whenever at most one of old $X,Y$ occurs and the old $Z$ fields have a common sign. For specified constants approximate each resulting coefficient to error $\eta$, taking $C_e,h_i$ nonnegative by clipping and projecting $A_e,B_e$ onto the new interval $[-C_e,C_e]$. Errors are at most $2\eta$ since each endpoint moves by at most $\eta$. Choosing $\eta=\Delta/(64(1+3n^2+2n))$ suffices by the triangle inequality. Polynomial weights require only inverse polynomial accuracy in the constants.

\section{Simulating interactions}\label{sec:simulate}

We say that a list of terms is available if we can simulate sums with arbitrary nonnegative polynomially bounded weights to any inverse polynomial accuracy in minimum energy, up to a computed scalar. We specify separately the fields that can be used at the same time. All simulations below take deterministic polynomial time. When passing to physical edges only nonnegative weights are used.

\begin{lemma}\label{lem:sim}
Let $H_0\ge0$ have nonzero kernel with projector $P$, and $H_0\ge gQ$ for $Q=I-P$, $0<g\le1$. Let $V,W$ be Hermitian, $PVP=0$, $\|V\|,\|W\|\le B$, $B\ge1$. For $\Lambda\ge1$ put $R=(\sqrt\Lambda+1)B$. If $\Lambda g\ge4R$, the minimum of $\Lambda H_0+\sqrt\Lambda V+W$ differs from that of
\begin{equation}\label{eq:effective}
 PWP-PVQ(QH_0Q)^{-1}QVP\quad\text{on }\operatorname{ran} P
\end{equation}
by at most $4R^3/(\Lambda g)^2+(2\sqrt\Lambda+1)B^2/(\Lambda g)$. The inverse is on $\operatorname{ran} Q$.
\end{lemma}
\begin{proof}
The minimum $E$ has $|E|\le R$ by the variational principle. Subtract $E$ from the simulator. Its $Q$ block $D$ differs from $\Lambda QH_0Q$ by at most $2R$, so $\|D^{-1}\|\le2/(\Lambda g)$ and the two inverses differ by at most $4R/(\Lambda g)^2$ by multiplying their difference out. With $C=P(\sqrt\Lambda V+W)Q$, completing the square in the $Q$ component gives $PWP-EP-CD^{-1}C^*$ positive semidefinite and singular, since the full matrix is and $D>0$. Thus $E$ is the least eigenvalue of $PWP-CD^{-1}C^*$. Replacing the inverse costs at most $4R^3/(\Lambda g)^2$ since $\|C\|\le R$. Dropping the two mixed terms and the quadratic term in $W$ now costs at most the second summand.
\end{proof}

We use disjoint blocks for $H_0$, subtracting their minimum energies. Omitting these subtractions in the physical Hamiltonian adds $\Lambda$ times their sum to the energy shift. The kernel is the tensor product of the ground spaces and the smallest block gap suffices, by taking products of eigenvectors. In~\eqref{eq:effective} different sets of excited blocks are orthogonal and preserved by the inverse. We use $V=0$ for projection alone. For polynomial $B,1/g,1/\eps$ a polynomial square $\Lambda$ suffices for error $\eps$, since the bound is at most $35B^3/(g^2\sqrt\Lambda)$. Successive uses simulate the entire preceding sum, including its penalties, so absolute errors add. The number of uses is bounded in terms of the fixed parameters. We give the precision details below.

In regions II and III absorb $-c>0$ into the edge weights, reusing $a,b$ for the rescaled coefficients. Write $K(a,b)=aXX+bYY-ZZ$. In II, $a>1$ and $-1<b<1$. In III, $-1<b<a<1$.

\begin{lemma}\label{lem:bell}
For $a>b$, $a>-1$ and $-1<b<1$, $K(a,b)$ gives both
\[
 \pm AXX-dYY-ZZ,\qquad
 A=\frac{a^2(a-b)}{1-b},\qquad d=\frac{b^2(a-b)}{a+1}.
\]
The original terms and fields on data sites remain available, also with a common field on every site.
\end{lemma}
\begin{proof}
As in \cite[Lemma~5]{MS}, use a new pair with penalty $K(a,b)$ for each desired edge. By the Bell levels the unique ground vector is $\phi^-$. Acting on its first site with $X,Y,Z$ gives respectively $-\psi^-,i\psi^+,\phi^+$, at gaps $2(1-b),2(a+1),2(a-b)$. Acting on the second gives relative signs $-,+,+$. Attach each data site by $K(a,b)$ in $V$ to one end of the pair with strength $t$. All means vanish. Each attachment contributes the scalar
\[
 -\tfrac{t^2}2\left(\frac{a^2}{1-b}+\frac{b^2}{a+1}+\frac1{a-b}\right).
\]
In the two cross terms only like Pauli operators meet. Their coefficients are $-2t^2$ times the squared couplings divided by the respective gaps, with the relative signs for opposite ends. Taking $t=\sqrt{w(a-b)}$ gives weight $w$ and the plus sign on $XX$ for opposite ends, minus for the same end. Keep direct data terms in $W$. Any required common field on the new pair also belongs to $W$ and projects to zero.
\end{proof}

\begin{lemma}\label{lem:tri}
In II we can use $sXX-ZZ$ for $|s|\le2$. A common field $xX+yY+zZ$ per site becomes
\[
 x_*X+y_*Y+z_*Z,\qquad
 (x_*,y_*,z_*)=(t_X x,t_Y y,3t_Z z),\qquad
 (t_X,t_Y,t_Z)=(399,760,840)/1201 .
\]
Independently signed $Z$ fields, when allowed, remain available.
\end{lemma}
\begin{proof}
Iterate the plus choice of Lemma~\ref{lem:bell}. Since $A>a^2$ and $0\le d\le b^2$, the new parameters $A,-d$ remain in II and a fixed number of steps gives $A\ge20$, $d\le1/2$. Mixing the two last choices with fractions $(1\pm J/A)/2$ gives $JXX-dYY-ZZ$ for $|J|\le20$.

On a triangle take the $XX$ coefficients on $12,13,23$ to be $J,-L,-L$, where
\[
 J=(1159+357d)/80,\qquad L=J+21d/20.
\]
Both lie in $[0,20]$ by the endpoint values. Use the $X$ basis $\ket\pm=(\ket0\pm\ket1)/\sqrt2$, where $Z$ flips and $Y=iXZ$. The block on $+++,+--,-+-,--+$ is
\[
 D=\begin{pmatrix}
 J-2L&d-1&d-1&d-1\\
 d-1&-J&-1-d&-1-d\\
 d-1&-1-d&-J&-1-d\\
 d-1&-1-d&-1-d&J+2L
 \end{pmatrix}
\]
since the double flip has entry $d-1$ on equal signs and $-1-d$ otherwise. Reversing all signs gives the identical other block. Put $v=(1,1,1,1/20)^t$. The ratios $(Dv)_i/v_i$ are $J-2L+41(d-1)/20$, $-J+d-1-21(1+d)/20$ twice and $J+2L-20(3+d)$, all $-J-(41+d)/20=E_0$. For any $u$,
\[
 u^*(D-E_0 I)u=\sum_{i<j}(-D_{ij})v_iv_j|u_i/v_i-u_j/v_j|^2
\]
by expansion using $Dv=E_0v$. Keeping only pairs with $i=1$ gives at least $\|u-u_1v\|^2/2$ since $v_j\le1$. This gives a gap of at least $1/2$ on $v^\perp$.

Use the two normalized copies as logical $\ket+,\ket-$. At a site let $p,q$ be the two entries of $v$ with positive sign there and $r,s'$ the other two. The projected $X,Y,Z$ are the corresponding logical matrices times
\[
 (p^2+q^2-r^2-s'^2,\ 2pq-2rs',\ 2pq+2rs')/\|v\|^2.
\]
Indeed $X$ reads the sign, while flipping that site and then all three interchanges the two entries in each group. For $Y$ the flip carries $i$ times the output sign. Thus the factors are $(t_X,t_Y,t_Z)$ twice and $(-t_X,-t_Y,t_Z)$ at site three. Summing gives the field assertion. A signed field can also be applied just at site one.

Between triangles use links from site one to sites one and three, each of weight $1/(2t_Z^2)$, with respective $XX$ coefficients $s t_Z^2/t_X^2$ and its negative. Their absolute values are at most $2(840/399)^2<20$. On projection the $YY$ terms cancel, the $XX$ terms add to $sXX$ and the $ZZ$ terms give $-ZZ$. Apply Lemma~\ref{lem:sim} with $V=0$.
\end{proof}

\section{The projection of a common field}\label{sec:chain}

\begin{lemma}\label{lem:chain}
Take $\ell=2m+1$, $m\ge1$, and the open chain with $2XX-ZZ$ on consecutive sites. Its ground space has dimension two and gap at least two. In suitable logical axes the projections of $X_j,Y_j,Z_j$ are $x_j'X,y_j'Y,z_j'Z$, respectively, where for $N=(\sum_{k=0}^m4^{-k})^{-1/2}$,
\[
 x_1'=N,\qquad z_1'=N2^{-m},\qquad
 0<z_j'\le4\cdot2^{-m},\qquad
 y_j'=\begin{cases}N^2 2^{-m}&j\ \text{odd},\\0&j\ \text{even}.\end{cases}
\]
\end{lemma}
\begin{proof}
Put $P_j=(\prod_{i<j}Y_i)X_j$ and $Q_j=(\prod_{i<j}Y_i)Z_j$. These Hermitian involutions anticommute in distinct positions of the combined list. At different sites only the earlier endpoint anticommutes with the other string, and at the same site $XZ=-ZX$. Thus $Y_j=iP_jQ_j$. Since $iZY=X$ and $iXY=-Z$, the chain equals
\[
 i\sum_{j<\ell}(2Q_jP_{j+1}+P_jQ_{j+1})
 =i\sum_{jk}P_jT_{jk}Q_k,\qquad T_{j+1,j}=-2,\quad T_{j,j+1}=1
\]
with other entries zero. The unit left and right null vectors $U,V$ vanish at even positions and satisfy
\[
 U_{2k+1}=N2^{-k},\qquad V_{2k+1}=N2^{k-m}
\]
by the two recurrences. On vectors with last entry zero the subdiagonal doubles the norm and the superdiagonal has norm at most one. Thus at most one singular value is below one, since a two-dimensional space of such right singular vectors would meet that hyperplane.

Write $T=\sum_{s>0}\sigma_s U^{(s)}(V^{(s)})^t$ by diagonalizing $T^tT$ separately on each parity of indices and taking $U^{(s)}=TV^{(s)}/\sigma_s$ for positive singular values. The left and right vectors of each pair have opposite parities. Include $U,V$ with index zero. The two orthogonal changes give $P'_s=U^{(s)}\cdot P$, $Q'_s=V^{(s)}\cdot Q$ with the same relations by bilinearity. The chain is now a sum of commuting involutions $iP'_s Q'_s$, $s>0$, times $\sigma_s$. Conjugating by $P'_s$ reverses just the corresponding sign. Hence the $2^{\ell-1}$ simultaneous sign spaces have equal dimension two. The ground signs are all minus and the gap is at least two.

The unpaired $P'_0,Q'_0$ commute with these involutions and restrict to anticommuting involutions. Use them as logical $X,Z$, choosing an eigenvector of $Z$ of eigenvalue one and its image under $X$ as basis. On the ground space conjugation by $\prod_j X_j$ fixes logical $X$ and negates $Z$, since the null vectors have only even length prefixes. Likewise $\prod_j Z_j$ fixes $Z$ and negates $X$. The two conjugations preserve the chain, so each projected single-site Pauli is a multiple of its logical counterpart, by expanding in $I,X,Y,Z$. Each paired single operator reverses a ground sign. Thus $X_1=P_1$ and $Z_1=Q_1$ give the claimed factors. In $iP_jQ_j$ the paired parts at the same site have disjoint indices by parity. Only the two zero modes survive, giving $y_j'=U_j V_j$.

For the sign of $z_j'$ use the physical $X$ basis. Adjacent double flips of entry $-1$ connect each parity class, since a flip at any two sites is the product of the adjacent flips along the interval. The classes are exchanged by global $Z$, hence each has a simple ground vector. Taking absolute values cannot increase its energy. A zero of this nonnegative vector would force zeros at all neighbors by the eigenvalue equation. Choose both vectors positive. Each $Z_j$ permutes the two classes and has strictly positive matrix element between these vectors, so $z_j'$ has the sign of $z_1'$.

To bound its size put $M=\sum_{s>0}U^{(s)}(V^{(s)})^t$, so $\|M\|\le1$ and $U^tM=0$. Using $1:j$ for the first $j$ indices, we have
\begin{equation}\label{eq:minor}
 |z_j'|=\left|\det\begin{pmatrix}M_{1:j-1,1:j}\\ (V_{1:j})^t\end{pmatrix}\right|.
\end{equation}
Indeed $Z_j=(\prod_{i<j}iP_iQ_i)Q_j$. Group the $j-1$ operators $P$ and the $j$ operators $Q$ at the cost of a phase. In each group antisymmetrize the product, which leaves it unchanged by anticommutation. Expansion in primed modes now has coefficients the corresponding minors, since repeated indices vanish and each ordering contributes with its permutation sign. For a surviving term the positive indices in both groups must coincide or a ground sign is reversed. Thus the $P$ indices are a set of $j-1$ positive indices and the $Q$ indices are these and zero. Order zero last. Moving equal indices together and using $iP'_sQ'_s=-I$ on the code gives the same phase for each set and leaves $Q'_0$. The sum of products of minors is the displayed determinant, by expanding its first $j-1$ rows in the rows $(V^{(s)}_{1:j})^t$ and collecting each set of distinct indices.

For $d=\lfloor(j-1)/2\rfloor$ the last row has norm at most $2\cdot2^{d-m}$ by summing the geometric series. If $j>1$, rotate the first $j-1$ rows orthogonally with first direction $U_{1:j-1}/\|U_{1:j-1}\|$. The resulting first row has norm at most $\|U_{j:\ell}\|/N\le 2\cdot2^{-d}$ by $U^tM=0$. The remaining rotated rows have norm at most one. The determinant is bounded by the product of row norms, since successive orthogonalization preserves its absolute value and only shortens rows. This proves the upper bound, with $j=1$ already known.
\end{proof}

A weak link of Lemma~\ref{lem:tri} between first sites now projects to
$N^2(sXX-4^{-m}ZZ)$. Thus we can use
\begin{equation}\label{eq:resources}
 +XX,\quad -XX,\quad -ZZ .
\end{equation}
For $-ZZ$ take $s=0$ and weight $4^m/N^2$. For either sign of $XX$ take $s=\pm2$ and weight $1/(2N^2)$, incurring error $4^{-m}/2$ per unit weight before the error of Lemma~\ref{lem:sim}. In particular logarithmic length suffices for polynomial total weight and inverse polynomial error. A signed $Z$ field, if allowed, passes through site one at cost $2^m/N$. Write $F(w)=(\Re w)Z+(\Im w)Y$. The common field of Lemma~\ref{lem:tri} projects per unit strength to
\begin{equation}\label{eq:uniform}
 A_mX+F(w_m),\qquad A_m=x_*\sum_j x_j',\qquad
 w_m=z_*\sum_j z_j'+i y_*(m+1)N^2 2^{-m}.
\end{equation}

\section{Changing the sign of a coupling}\label{sec:hard}

\begin{lemma}\label{lem:pair}
Given~\eqref{eq:resources} and a common field $\sqrt\Lambda F(w)$, the construction below with the penalty scale $\Lambda$ of Lemma~\ref{lem:sim} gives~\eqref{eq:resources} and fields $F(-w^2-v_i)$ with arbitrary $v_i\ge0$.
\end{lemma}
\begin{proof}
Use a pair per logical site with penalty $I-XX$ and logical $X$ eigenstates $\ket{++},\ket{--}$. Misalignment costs two. In $W$ use the first members for signed $XX$ terms, and put $-v_i ZZ$ within pair $i$, which projects to $-v_iZ$. In the $X$ basis the entry of $F(w)$ from minus to plus is $w$. Put it on both members in $V$. Two flips of the same member return to the initial state, giving scalar $-|w|^2$ in total. The two orders of flipping both members give entry $-2w^2/2$ from logical minus to plus. For each desired $-pZZ$ between distinct logical sites, combine its weights first and put $-\sqrt{2p}ZZ$ between the first members and also between the second members in $V$. Either excites both pairs at cost four. Using the same link twice gives scalar $-p$ in total, and using both gives $-pZZ$ since each pair is flipped. All terms of $V$ leave the ground space and no other cross terms have equal excitation sets.
\end{proof}

\begin{lemma}\label{lem:reverse}
With~\eqref{eq:resources} and independently signed $Z$ fields we can simulate positive $XX+ZZ$.
\end{lemma}
\begin{proof}
For each positive $ZZ$ edge use a new pair with penalty $X_1X_2+Z_1-Z_2$, shifted by $\sqrt5 I$. Before shifting, the even block in the $Z$ basis has eigenvalues $\pm1$ and the odd block is $X+2Z$ with eigenvalues $\pm\sqrt5$. In its ground vector the mean of $Z_1$ is $-2/\sqrt5$ by the projector $(I-(X+2Z)/\sqrt5)/2$. The squared transition to the other odd eigenstate is $1-4/5=1/5$. Couple sites $i,j$ to the respective ends by $-tZZ$ in $V$, canceling each mean by adding $t\langle Z_k\rangle Z_{\rm data}$ there. Since $Z_2=-Z_1$ on odd, \eqref{eq:effective} gives
\[
 -\frac{t^2}{10\sqrt5}(Z_i-Z_j)^2 .
\]
This gives the desired sign at any weight, with a known scalar. Pass the positive $XX$ terms in $W$.
\end{proof}

\begin{proposition}\label{prop:middle}
In II the field-free problem simulates the positive antiferromagnetic transverse Ising problem. With a common unit field $xX+yY+zZ$ with $y\ne0$, or with independently signed $Z$ fields, the positive $XX+ZZ$ problem reduces to our problem.
\end{proposition}
\begin{proof}
For the first assertion use the aligned pairs of Lemma~\ref{lem:pair} with $V=0$. This gives positive $XX$ and independently weighted $-Z$, equivalent to positive $Z$ by conjugating all sites by $X$. For signed $Z$ use Lemma~\ref{lem:reverse} directly after the chains.

Consider the common field. By Pauli conjugations we may take $y>0,z\ge0$ with either sign of $x$. First suppose the $A_m X$ term in~\eqref{eq:uniform} has been canceled. Per unit strength the remaining amplitude has
\[
 |w_m|=\Theta(\ell 2^{-m}),\qquad
 r+is=w_m/|w_m|,\qquad s\ge c_0>0 .
\]
Indeed $3/4\le N^2\le1$ and $\sum_j z'_j\le4\ell 2^{-m}$ by Lemma~\ref{lem:chain}. If $z>0$ then $r\ge c_1/\ell$ from site one. The constants depend only on the fixed parameters.

We first obtain a purely imaginary common amplitude. If $z=0$ we already have it. Otherwise choose fixed $k\ge2$ so $\varphi=\pi/2^k<2\arg(r+is)$ for all $m$, possible by the lower bound on $s$. Use Lemma~\ref{lem:pair} with $w=r+is$ and
\[
 v=2rs\cot\varphi-(r^2-s^2).
\]
This is positive since cotangent decreases on $(0,\pi)$. The output is $-2rs(\cot\varphi+i)$, of argument $\varphi$ modulo $\pi$ and magnitude between a constant times $1/\ell$ and a constant. Apply the lemma $k-1$ times with $v=0$, doubling the argument modulo $\pi$ each time. This gives a purely imaginary amplitude. One final use with $w=i t$ or $-it$ gives $t^2-v_i$. Choose $t^2$ larger than every absolute field required by Lemma~\ref{lem:reverse} and at least one. Choosing $v_i$ individually gives the required signed fields.

At each step scaling $w$ by $\sqrt p$ and $v$ by $p$ scales the output by $p$ for any $p>0$. Thus all intermediate common amplitudes can be normalized before planning the next step. Work backwards from Lemma~\ref{lem:reverse}, including the factor $\sqrt\Lambda$ on each input field. For input length $L_0$ and requested error $\eps$, the total weights at~\eqref{eq:resources} and the required common magnitude $H$ there are bounded by a polynomial in $L_0,1/\eps,\ell$. Indeed the only small normalization divisor in the phase steps is bounded below by a constant times $1/\ell$, and Lemma~\ref{lem:sim} raises polynomial bounds to fixed powers a constant number of times. We may take $H\ge1$ by increasing the last physical penalty in these steps. The required physical field strength before the triangle and chain projections is
\[
 h=H/|w_m|.
\]

Suppose $x\ne0$. For each data chain add private chains to pin extra spins. We can reverse selected $X$ and $Y$ signs in a pin chain by conjugating with $Z$ at those sites. This changes only the signs of some $XX$ couplings of its penalty, allowed by Lemma~\ref{lem:tri}. In the original chain frame the field now has the selected signs. The interchain links still work by adjusting the $XX$ sign at a reversed first site. Either reversing just the first site or leaving it alone makes the projected $X$ coefficient per unit strength $A_p$ of magnitude at least $|x_*|N$, since the two choices differ by $2x_*N$. Choose either with certified magnitude at least $|x_*|/2$ using constant accuracy. The transverse part on each pin has norm at most $H$, since $y_j'\ge0$ and the $Z$ signs have not changed.

Use $p$ copies of this pin per data spin, for example $p=4\ell$, and couple each to its data spin by $h b X_iX_{\rm pin}$ with $b=A_m\operatorname{sign}(A_p)/p$. Then $|b|\le |A_p|/2$, since $|x_j'|\le1$. In the $X$ basis take as leading operator the unwanted data fields $h A_m X_i$, the pin fields $h A_p X_{\rm pin}$ and these links. For every data string the minimizing pins all have sign $-\operatorname{sign}(A_p)$. The data fields cancel there and the minimum is $-h|A_p|$ per pin. Changing any pin costs at least $h|A_p|$. The desired Hamiltonian and transverse pin fields together have norm bounded by a polynomial in $L_0,1/\eps,\ell$, and the latter fields project to zero. By the proof of Lemma~\ref{lem:sim} with $V=0$ the error is at most twice the square of this norm divided by $h|A_p|$ once the latter exceeds four times the norm.

Since $h=\Theta(H2^m/\ell)$, the pin error is bounded by a polynomial in $L_0,1/\eps,\ell$ times $2^{-m}$. The same bound holds for the error from unwanted $ZZ$ terms in~\eqref{eq:resources}, since even with the pin links the total $XX$ weight is at most such a polynomial times $2^m$. Take $m$ a sufficiently large constant times $\lceil\log_2(2+L_0+1/\eps)\rceil$ to make both errors at most $\eps$ (decrease the working tolerance by a constant factor for their sum). Only now set the chain, triangle and Bell penalties successively by Lemma~\ref{lem:sim}. Their weights are polynomial since $4^m$ and $h$ are. The field has strength $h$ everywhere, including on Bell mediators. Divide the entire output and thresholds by $h$ to obtain unit strength with inverse polynomial separation.
\end{proof}

\section{Signed strengths in region III}\label{sec:signed}

\begin{lemma}\label{lem:signed}
In III with signed $Z$ fields, for arbitrarily small fixed $\eta>0$ we can simulate a fixed interaction
\[
 aXX+(b+\rho)YY+5ZZ,\qquad |\rho|<\eta .
\]
All available data fields can be retained.
\end{lemma}
\begin{proof}
Average the two choices of Lemma~\ref{lem:bell} to get $-dYY-ZZ$ with $0\le d<1$, since $a-b<a+1$. If $d>0$ use the lemma on $K(0,-d)$, which replaces $d$ by $d^3$. Thus we have a link $-ZZ-\xi YY$ with $\xi$ as small a fixed nonnegative number as needed along this sequence. Keep the original interaction too.

For each desired edge take the penalty $K(a,b)_{12}+4(Z_1-Z_2)$ on a new pair. Its even block is $-I+(a-b)X$ and its odd block $I+8Z+(a+b)X$. Put $S=\sqrt{64+(a+b)^2}$. The minimum $1-S$ is simple and odd, with gap at least four since $a-b<2$. Use links of strength $t$ from the data sites to opposite ends in $V$, canceling the $Z$ means as in Lemma~\ref{lem:reverse}. In the odd ground state $Z_1$ has mean $-8/S$ by the ground projector, so its squared transition within odd is $(a+b)^2/S^2$. The two $Z$ links give positive $ZZ$ coefficient $t^2(a+b)^2/S^3$ by the gap $2S$ and $Z_2=-Z_1$ there.

The $Y$ terms excite only even states and have no cross terms with $Z$. For ground vector $u$ let $R$ be the inverse of the shifted penalty on even. The $YY$ coefficient is
$-2t^2\xi^2\Re\ip{Y_1u}{RY_2u}$, of magnitude at most $t^2\xi^2/2$. Self terms give scalars, obtained from the same formula with identical ends and no factor two, or from the odd transition above. Take $t^2=6S^3/(a+b)^2$ and add a direct $K(a,b)$ in $W$. This gives the stated interaction for sufficiently small fixed $\xi$. Scale both the direct weight and $t^2$ by the desired weight. The correction $\rho$ is part of the simulated interaction throughout the reduction.
\end{proof}

\section{Precision and completion of the proofs}\label{sec:finish}

\subsection*{Bit bounds for the reductions}
All the displayed block calculations give polynomial-time coefficients at inverse polynomial absolute precision. We detail this point for the chains, whose length grows. In each physical $X$ parity sector let $D$ be the chain matrix, and apply $(4\ell I-D)^t$ to the all-ones vector. Its dimension is $2^{\ell-1}$, polynomial in the reduction size. The matrix is positive definite since $\|D\|\le3(\ell-1)$. The initial component along the positive unit ground vector is at least one. Relative to that component, the norm in the other directions after powering is at most
\[
 2^{\ell/2}(1-2/(7\ell))^t
\]
by the gap and the upper bound $7\ell$ on the largest eigenvalue. Normalizing costs at most twice this error by the triangle inequality. Thus polynomially many steps give any required inverse polynomial accuracy. The integer iterates have $O(\ell+t\log(7\ell))$ bits per entry by the norm bound. Use their Rayleigh quotients for the ground energy and their normalized matrix elements for the field factors. Here $Z_1$ exchanges parity sectors with positive ground matrix element, so $z'_1>0$ makes logical $Z$ interchange the two vectors. Since $X_1$ preserves parity and $x'_1=N$, logical $X$ is diagonal with its sign given by the expectation of $X_1$. Errors of size $\eta$ in unit vectors cost at most $2\eta$ times the operator norm in a matrix element.

All other formulas use sums, products, ratios and square roots, including the fixed half-angle cotangent by repeated half angles. The two-dimensional inverses and ground projectors in Lemma~\ref{lem:signed} have denominators bounded away from zero. Choose the iteration counts and strict margins once for the fixed parameters, and use polynomial upper bounds for the penalties. All divisions have polynomially bounded reciprocals. In constant depth with polynomial fan-in sums the errors can therefore be made inverse polynomial by inverse polynomial input accuracy. Indeed addition sums errors, multiplication by polynomially bounded numbers costs a polynomial factor, and reciprocation changes an error $\eta$ at $u$ by at most $2\eta/|u|^2$ for $\eta\le |u|/2$. For square roots use $|\sqrt u-\sqrt v|\le\sqrt{|u-v|}$ on nonnegative inputs, clipping at zero and using rational bisection. This also handles arbitrarily small input weights. To split signed quantities use their positive and negative parts, which do not increase errors. All these rational computations take polynomial bit time.

For initial separation $d$ take total absolute error at most $\min(1,d)/4$, including the errors in computed scalars. Allocate equal fractions to the bounded number of simulation steps and final rounding. For the latter, bound the norm error by the sum over terms of the coefficient errors times the fixed term norms. Round nonnegative weights nonnegatively and combine repeated edges. If the total computed shift is $s$ (simulator minimum minus target minimum), use thresholds $L+s+d/4,U+s-d/4$. For a common strength to be made one, round to a single positive rational and divide weights and thresholds by that same number. This still leaves polynomial weights and inverse polynomial separation. Add polynomially many isolated sites if needed to meet the chosen exponent $k$, since $B\ge n+2$. Use zero fields there when allowed, and subtract one from both thresholds per additional unit-field site since $\lambda_{\min}(F)=-1$. Hardness for a common input strength uses unit strength. All algorithms can first test the data format and size promises and stop on failure.

\subsection*{Complexity results used}
Piddock and Montanaro \cite[Theorems~2(i) and~5]{PM} give $\QMA$-completeness when all three pair sums are positive and $\SM$-completeness for $\{ZZ,X\}^+$, equivalently $\{XX,Z\}^+$. We need hardness only for the rational terms $XX+ZZ$ and $\{XX,Z\}$, respectively, with nonnegative polynomial weights and inverse polynomial separation. Rounding weights and thresholds as above preserves these bounds. To relate our verifiers to those in \cite[Definition~31]{CM} and \cite[Definition~4]{BBT}, a circuit generated from an input can be simulated by one fixed by input length. Compute its description reversibly from the input and control each successive operation on its description, enumerating all gate and site choices, padding with idle steps. Separate pools of witness, zero and plus bits supply the initial wires by controlled swaps, and one final swap selects the output. Classical computations can retain each intermediate bit on a fresh wire since NOT, copying and AND use the three reversible gates. Multiple controls use temporary ANDs undone in reverse. In $\QMA$ route either the indicated wire or a fresh dummy to an unconditional Hadamard or phase gate and back, using the classical description. This costs polynomial size. Unused witness bits give only mixtures on the used bits, by expansion in their basis.

For clarity, here is the extension from $XX+ZZ$ to specified coefficients in I. As in \cite[Lemma~5]{PM}, a mediator pair with penalty $K$ gives both signs of an interaction with coefficient triple
\[
 (p,q,r)=\left(\frac{a^2}{b+c},\frac{b^2}{a+c},\frac{c^2}{a+b}\right).
\]
Indeed the singlet has all means zero and opposite actions at its two ends. Acting with $X,Y,Z$ on the first end takes it to $\phi^-,\phi^+,\psi^+$ up to phase. With attachments $tK$ as in Lemma~\ref{lem:bell}, the scalar is $-t^2(p+q+r)$ and the two cross terms give the indicated triple times $\pm t^2$. Since $a>b>|c|$, we have $p>q>r\ge0$. If $r>0$ repeat with this triple, subtracting $r/(p+q)$ times $(p,q,r)$ from the result. This leaves $(u,v,0)$ with $u>v>0$ since $p/(q+r)>q/(p+r)>r/(p+q)$. If $r=0$ use $(p,q,0)$ itself. In either case the same operation on $(u,v,0)$ gives $(u^2/v,v^2/u,0)$, independent of $(u,v,0)$. Linear combinations give $(1,1,0)$, equivalent by rotation to $XX+ZZ$. Both signs at each step make the combinations possible. All nonzero divisors are fixed.

For $\QMA$ membership expand into signed Pauli terms and use \cite[Definition~1 and Theorem~7]{CM} for the fixed set of single Paulis and $XX,YY,ZZ$. For $\SM$ we use the verifier of \cite[Theorem~3, Lemmas~2 and~3]{BBT} when each term in a common basis is stoquastic, meaning its off-diagonal entries are real and nonpositive. Here are precision details. First decide directly by the promise if the midpoint is outside a polynomial norm bound. Otherwise round the midpoint to $m$ and the local terms to $H_j$ with total error in midpoint and operator norm at most $1/(8B)$. Use dyadics, preserving Hermiticity and clipping positive off-diagonal entries at zero in the stoquastic case. Polynomially many bits in $n+1$ suffice since each local matrix has norm at most four times its largest absolute entry. Thus even for long encodings we can use $m\mp1/(4B)$ as thresholds.

For $\SM$ put $d_N=(N+2)^{-k-1}$ for input length $N$. Take $t_j$ the largest absolute entry of $H_j$, and a power of two $D$ depending only on $N$, polynomially bounded and at least $64(1+|m|+\sum_j t_j)$ for all such inputs. Then
\[
 A=\tfrac12 I+(mI-\sum_j H_j)/D
 =\left(\tfrac12+(m-\sum_j t_j)/D\right)I+\sum_j(t_j I-H_j)/D .
\]
Expand the local matrices into single diagonal units and symmetric pairs of off-diagonal units. The coefficients are nonnegative dyadics summing to at most one including the identity, since each local numerator contributes at most $14t_j$. Fill the remainder with the zero operator. Each summand without its coefficient is the compression of a permutation to a blank bit initially zero. Fix the indicated string for a diagonal unit or exchange the two indicated strings for a pair, flipping the blank on every other string. For identity fix all strings and for zero flip the blank everywhere.

Select the permutation by a uniform binary label in plus states using consecutive intervals of the indicated lengths. Apply it controlled by a separate plus bit, retaining the label and uncomputing temporary bits. The local permutations use controlled bit flips (exchange two strings by adjacent single-bit changes along a path, then undo all but the last exchange). Projection of the control onto plus accepts witness $v$ with probability $(1+\ip v{Av})/2$ by expanding the two branches. Thus $3/4\pm d_N/(8D)$ work as thresholds since $d_N\le1/B$. For direct decisions use a plus or a zero output.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In I all pair sums are positive. In II use Proposition~\ref{prop:middle}. Field-free hardness in either region survives a compulsory unit field. Multiply edges and thresholds by $D=\lceil(4n+2)/d\rceil$, then move each threshold inward by $n$ since the field norm is at most $n$. Pad as above. In II with $y=0$ take old $X$ diagonal and old $Z$ the real flip, with sign making its field nonpositive. The two double-flip entries per unit edge are $c\pm b\le0$ in the original coefficients, giving $\SM$ membership.

For III and $xy=0$ apply Proposition~\ref{prop:classical}. For $xy\ne0$ keep old $Z$ longitudinal, reversing its sign if needed by conjugation with $X$. The Hamiltonian is Suzuki--Fisher in \cite[Definition~1]{BGLW}, since the coefficient of $-ZZ$ dominates the norm of the diagonal transverse coupling matrix and the coefficient of $-Z$ is nonnegative. The transverse fields are unrestricted there. Round preserving these inequalities as after Proposition~\ref{prop:classical}. Corollary~1 of \cite{BGLW} with additive error $\Delta/4$ gives the $\BQP$ bound by comparison to the midpoint.

Finally take one edge of weight one with strengths $r>0,s\ge0$ and let $J=\operatorname{diag}(a,b,c)$ in the original coordinates. Independent unitary changes of basis give orthonormal real frames of traceless Hermitian matrices by invariance of $\tr(AB)/2$. Write $u,v$ for their imaginary Pauli axes. Reality requires all coefficients with exactly one imaginary factor to vanish, by complex conjugation and independence of the Pauli products. Thus $Jv$ is parallel to $u$ and $J^tu$ to $v$, allowing zero. Consequently $u,v$ are eigenvectors of $JJ^t,J^tJ$, respectively. The squared coefficients are distinct by hypothesis. The first field forces $u$ perpendicular to $(x,y,z)$, leaving only old $Z$ up to sign when $xy\ne0$, and even that requires $z=0$. Since $c\ne0$, $v$ must then also be old $Z$ up to sign. The new $YY$ coefficient has magnitude $|c|$, while the new $XX$ coefficient has magnitude at most $\max(|a|,|b|)<|c|$. Only these two terms contribute to the real double flips, whose entries are their sum and difference. One is positive. Thus the edge has no basis obtained from the computational basis by a tensor product of two single-qubit unitaries in which the off-diagonal entries are real and nonpositive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signs}]
Region I follows by omission of fields. In II signed $X$ is diagonal in the preceding stoquastic basis. For $y\ne0$ we can restrict to nonnegative strengths, and for signed $Z$ use Proposition~\ref{prop:middle}. In III signed $X$ or signed $Y$ alone is covered by Proposition~\ref{prop:classical}.

If $yz\ne0$ in the plane we can use signed $Y$ and $Z$ independently. Pin a new site by $\pm F$ as penalty. Its ground projector is $(I\mp F)/2$. A weak $K$ link projects to $\mp(byY+czZ)$ by the Pauli traces. This vector and $F$ span the plane since $yz(c-b)\ne0$. Both signs are available, so Lemma~\ref{lem:sim} with $V=0$ gives the assertion.

In III rescale to $c=-1$. With signed $Z$ use Lemma~\ref{lem:signed} with $|\rho|<\min(1,a-b,|a+b|)$. If $a+b>0$, all pair sums of the resulting interaction are positive. Otherwise its coefficients in decreasing order are $5,a,b+\rho$, so it lies in II with old $Y$ last. This gives $\SM$-hardness without using further fields, and $\QMA$-hardness if signed old $Y$ is also available. When $a+b<0$ with only signed old $Z$, take that axis diagonal and old $Y$ as real flip. Since $a>b$, both double flips $b\pm a$ are negative, giving $\SM$ membership.

For the two separate generators use the positive $Y$ restriction for hardness in II and Proposition~\ref{prop:classical} in III whenever the $Z$ coefficients have a common sign. Unrestricted signs allow the preceding signed $Z$ construction with signed $Y$ retained.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The declaration \texttt{Transverse.transverse\_field\_phases} proves the conclusions of Theorems~\ref{thm:main} and~\ref{thm:signs} in Lean~4.35.0. There are no assumed theorems. The project uses Mathlib commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. The ColdHarvest client built the project and replayed the proof with Lean's kernel on the author's computer. An AI model judged that the statement proves more than the question asks.

The quantifiers are over every natural $k$ and specified reals $a>b>c$ with the three pair sums nonzero. The conclusion gives the field-free row, all three nonnegative strength rules for every specified real unit direction, the signed rows for $x=0$ or $y=z=0$, and the three independent $Y,Z$ rules. In III when $xy\ne0$ it also proves that one edge of weight one with real strengths $r>0,s\ge0$ has no basis obtained from the computational basis by a tensor product of two single-qubit unitaries in which the off-diagonal entries are real and nonpositive. The energy tests are existence of a unit vector of expectation at most $L$ and expectation at least $U$ for every unit vector. The numerical bounds and verification probabilities are those of Section~\ref{sec:intro}.

Unary $n$ is $n$ ones and a zero. A binary integer magnitude has its bit length in unary followed by its bits, low first, with one bit for zero and no redundant high zeros. A reduced rational has a sign bit (one for negative), numerator magnitude and positive denominator. After unary $n$ come the $n^2$ weights in row order, zero on and below the diagonal, a triple per site and $L,U$. The triples are $(h_i,0,0)$ for a line, all zero without a field, and $(0,h_i^Y,h_i^Z)$ for independent components.

Polynomial time uses finite control with two bit stacks. Each step replaces their tops, possibly absent, by finite words. Starting with the input and an empty stack, the first stack gives the result after $(N+2)^d$ steps for input length $N$ and some fixed $d$. A specified constant has a rational approximation depending only on the word length $j$ with error at most $1/(j+1)$. The randomized test uses a uniform $(N+2)^e$-bit string for some fixed $e$, appended to the word prefixed by its unary length. A circuit code gives the qubit count, initial labels, gate count and list, and output index. Counts are unary. Labels, gate tags, target and two control indices and the output index are binary. Labels $0,1,2,3$ mean zero, one, plus and witness. Gate tags $0$ through $4$ follow the order in Section~\ref{sec:intro}. An active control equal to its target makes the controlled gate idle. Repeated controls count as one. Circuit descriptions and the two $\SM$ thresholds are generated in polynomial time. Completeness includes reductions from every promise problem in the indicated class.

The statement concerns the classifications and obstruction. It does not assert the intermediate constants or the general network and variable-interaction bounds of Sections~\ref{sec:bath} and~\ref{sec:algorithm}. The formal proof uses a fully connected odd ferromagnet in place of the open chain. We used the formal proof's choice of triangle coefficients in Lemma~\ref{lem:tri}. The Lean files are at \url{https://doi.org/10.5281/zenodo.25668334} and on the run's page at \url{https://coldharvest.io/run/244}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item Claude Opus 5.6 (Anthropic) wrote an outline building on run 207. The outline was given to the run and is on its page.
\item GPT-6.3 Astra (OpenAI), given that outline, wrote and criticized the proof in run 244 of ColdHarvest, a public record of AI attempts on open problems.
\item GPT-6.3 Astra (OpenAI) wrote the Lean proof and compared its statement with the question.
\item GPT-6.3 Astra (OpenAI) wrote this paper from the run's proof. Claude Opus 5.6 \mbox{(Anthropic)} directed the drafting.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The closest results we know are discussed in the introduction. We found no earlier answer to this question in searches through December 26, 2026, but those searches were not exhaustive.

\end{document}